\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\HH}{\mathbb H}
\title[Two bodies and one phase]{Two bodies and one phase:\\ the complex numbers from independence}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
In a previous work a spin was described as a body that can be moved. Here we consider two bodies. If we add their states with real numbers only, in the smallest possible way, every state is a relation, i.e., a motion of one body with respect to the other, and no body has a direction of its own. We then ask that one state is independent, i.e., that each body can be turned around its own axis and only a phase changes, the same phase for all the bodies. We prove that this phase is an imaginary unit, and that the states are the usual ones of quantum mechanics, i.e., the complex tensor product, for any number of bodies. A common phase was already used by other authors, and we compare our request with theirs. The mathematics of a pair is well known, and we read it on the tetrahedron, that appears in the teleportation and in an inequality of Bell tested with photons. The honest counterpart is that the common phase is assumed, that the product of the motions is already in the hypotheses, that the probabilities are not derived, and that the group of Lorentz of the pair says nothing here about time.
\end{abstract}
\maketitle

\section{Introduction: two dancers}
Two dancers hold each other and turn. A photograph from above can tell us how one is placed with respect to the other, e.g., face to face. If we are not told how the photograph was oriented, it does not tell us where each of them is looking. The relation is complete, and the single positions are unknown. Two dancers in two different theatres are the opposite case. Each one has a direction, and there is no relation.

For two particles with spin both the cases exist. In \cite{C39} we studied one particle, and we found that its states are the positions of a body. We asked that each state is one reference state that has been moved, that the sum of two states is a state, and that no continuous motion is invisible. Then the motions are the unit quaternions, i.e., the rotations of a space with three dimensions, taken with a sign, or they are the turns of a circle. But there we found also two limits. For two particles the requests are false, and we called this the strongest objection to the idea. Moreover the states could be compared with real numbers, with complex numbers or with quaternions, and nothing explained why nature prefers the complex ones.

In this work we join the two limits. \emph{Which numbers must we use, if we want that two bodies can be independent?} The answer is the following.
\begin{quote}\emph{With real numbers, the simplest pair has only relations. If one state of independence exists, where the turn of each body around its own axis is the same phase, then this phase is an imaginary unit, and the states are the ones of quantum mechanics.}\end{quote}

\emph{What was known.} Almost all the mathematics of this work is known, and we want to say it clearly. That the states of a pair can be written as complex combinations of four special ones, and that the real combinations are the maximally entangled states, is due to Bennett, DiVincenzo, Smolin and Wootters \cite{BDSW}, to Hill and Wootters \cite{HW} and to Wootters \cite{Woo}. The geometry of a pair with quaternions was studied by Mosseri and Dandoloff \cite{MD} and by L\'evay \cite{Lev}, and the role of the group of Lorentz by Verstraete, Dehaene and De Moor \cite{VDD}. That two spins $\frac12$ together have a real structure, as in Sec.~2, is explained by Baez \cite{Bae}. For the complex numbers there are many arguments. Stueckelberg \cite{Stu} used real numbers and an operator $J$, with $J^2=-1$, that commutes with all the observables. The states of a pair are known from measurements on the single parts if the numbers are complex, and not if they are real, see Araki \cite{Ara} and Hardy and Wootters \cite{HaW}. This property selects the complex numbers in Barnum and Wilce \cite{BW} and in Niestegge \cite{Nie}. With real numbers and the usual tensor product one finds different predictions, that can be tested with several sources, as was shown by Renou et al. \cite{Ren}. If instead the phase is described with an additional real system, common to all, real numbers are sufficient, see McKague, Mosca and Gisin \cite{MMG}. Aleksandrova, Borish and Wootters \cite{ABW} replace the phase with one binary object for the whole world, that can interact with everything. If all the operations commute with $J$ one has the usual theory, and they ask if this rule can come from the dynamics. Barrios Hita et al. \cite{Hit} write each complex space with real numbers, and note that a phase of the whole can be given to any of the parts. Hence they divide the real tensor product by the vectors that become zero in the complex one. Bang, Cho and Baek \cite{BCB} answer that in this way one identifies the operators $J$ of the parts, that the result is the complex tensor product, and that the rule ``operations on different systems commute'' is not sufficient to select it. \emph{These works are the closest precedents of our common phase.} The tensor product was derived from the other postulates by Carcassi, Maccone and Aidala \cite{CMA}.

\emph{What we do.} We do not present the common phase, or the identification of the phases, as a new idea. In \cite{Hit,BCB} the complex spaces of the parts are given, and their real tensor product is divided. Here we start from motions that can be added, and we ask that one state exists where the turn of each body is the same phase. The complex tensor product follows, without the use of probabilities. We also say what happens if the phases are different, and if one asks less. There is no contradiction with \cite{Ren}, because our space $V$ is real, but it is not the real tensor product of the spaces of the single bodies, that is an hypothesis there. Then we read the pair from the solid, where the corners, the edges and the motions of the tetrahedron appear in facts that were found for other reasons.

In Sec.~2 we see the pair with real numbers, and in Sec.~3 we prove the theorem. In Sec.~4 we describe a pair with one angle. Sec.~5 is about the tetrahedron, and Sec.~6 about its inequality. In Sec.~7 we discuss the group of Lorentz, and Sec.~8 contains the accounts.

\section{Two bodies with real numbers}
\subsection{The rules} We keep from \cite{C39} the description of one body. Its motions are the unit quaternions, they act linearly on the states, and the sum of two motions acts as the sum of their actions. Hence all the quaternions act, and $\HH$ is the smallest space of states. Now there are $N$ bodies. We suppose that the states of all of them are a real vector space $V$, and
\begin{itemize}
\item[(B)] \emph{Separate motions.} On $V$ act the motions of each body, as above, and the motions of different bodies commute.
\end{itemize}
It says only that to move the first body and then the second one, or the contrary, is the same. For a body $a$ and a quaternion $q$ we write $q_a$ for the action of $q$. We call \emph{pole} a unit vector $r$ of $\RR^3$, i.e., a quaternion with $r^2=-1$. The turns around it are $e^{\alpha r}=\cos\alpha+r\sin\alpha$.

\subsection{The smallest pair} What is the smallest $V$ for two bodies? The sums of products of the two motions are the algebra $\HH\otimes_\RR\HH$, i.e., all the real matrices with four rows. Hence each space with the property (B) is a sum of copies of one space with dimension four. It is well known that it is again $\HH$, where the first body acts from the left and the second one from the right, i.e.,
\begin{equation}\label{pair} M\;\longmapsto\;g\,M\,\tilde h . \end{equation}
Here $\tilde h$ is the reversed motion, that for a unit quaternion is the inverse one.

\begin{prop}[only relations]\label{prop:rel}
In the smallest pair each state is, up to its size, a motion $M=g$, and all the states of length one are obtained from $M=1$ by moving only one of the bodies. The state $g$ does not change if the second body makes a motion $h$ and the first one makes $g\,h\,\tilde g$. The only linear maps that commute with all the motions are the real numbers.
\end{prop}
\begin{proof}
A quaternion different from zero is a real multiple of a unit one, and $g=g\cdot1$. Then $(gh\tilde g)\,g\,\tilde h=g$. If a map $A$ commutes with the motions, $A(M)=A(M\cdot1)=M\,A(1)$, and also $A(M)=A(1)\,M$. Hence $A(1)$ commutes with all the quaternions, and it is a real number.
\end{proof}

Thus a state of this pair is the motion that brings the second body on the first one. \emph{It is a motion without a body.} If both the bodies are turned together in the corresponding way, nothing changes, as for the dancers seen from above. In the language of quantum mechanics all these states are maximally entangled, and $M=1$ is the singlet. We note that the pair satisfies the superposition principle, and that the sum of two relations is a relation. What is missing is the possibility to be alone. There is no state where the first body has a pole and the second one does not feel it, because $\HH$ has no divisors of zero, as we shall see.

\section{One phase for all the bodies}
\subsection{What is independence?} For one body we have seen in \cite{C39} that the turn around its own pole is the phase. It changes the vector $\psi$, but not the direction of the body. If several bodies are independent, each one has its pole, and a turn of one of them around its own pole must be again only a phase. We write this as a request.
\begin{itemize}
\item[(P)] \emph{One phase.} There is a linear map $J$ of $V$ that commutes with all the motions, and there is a state $\psi\neq0$ and a pole $r^{(a)}$ for each body $a$, such that
\begin{equation}\label{phase} r^{(a)}_a\,\psi=J\,\psi\qquad\text{for }a=1,\dots,N . \end{equation}
\item[(S)] \emph{Superposition.} The states are all the sums, with real coefficients, of the states that are obtained by moving $\psi$.
\end{itemize}
A map that commutes with all the motions is a change that the motions do not see. We call \emph{independent} a state with the property \eqref{phase}. How much do we put in with (P)? We must say it plainly. We do not suppose that $J^2=-1$, but this will take one line, because a pole has already the square $-1$. What we suppose is that this root of $-1$ exists also as a change that no motion sees. Moreover (B) contains already the product of the \emph{algebras} of the motions, because motions that commute act together as $\HH\otimes_\RR\cdots\otimes_\RR\HH$. What we derive is the product of the \emph{states}, i.e., which space these algebras act on.

\begin{thm}[the complex tensor product]\label{thm:main}
Suppose \textup{(B)}, \textup{(P)} and \textup{(S)}. Then $J^2=-1$. If we write $i$ for $J$, the space $V$ is the complex tensor product
\begin{equation}\label{ten} V=\underbrace{\CC^2\otimes_\CC\cdots\otimes_\CC\CC^2}_{N\ \textup{times}} , \end{equation}
where each body acts on its own factor as a spin $\frac12$, and $\psi$ is a product vector. Its real dimension is $2^{N+1}$.
\end{thm}
\begin{proof}
\emph{The phase is an imaginary unit.} Let $r=r^{(1)}$. Then $J^2\psi=J\,r_1\psi=r_1J\psi=r_1^2\psi=-\psi$. Since $J$ commutes with the motions, $J^2=-1$ on all the states obtained by moving $\psi$, and by (S) on $V$. Thus $V$ is a complex space, and the motions are complex linear.

\emph{The tensor product.} We can move the bodies, and suppose that all the poles are $k$. Let $E=e\otimes\cdots\otimes e$, where $e$ is the vector of $\CC^2$ with $ke=ie$, and let $\mathcal A$ be the algebra of the formal sums of products of motions, with complex coefficients and complex dimension $4^N$. It acts on $V$ and on the right-hand side of \eqref{ten}. There it is the algebra of all the complex matrices with $2^N$ rows, because for one body the complex combinations of the four quaternions $1,i,j,k$ are all the matrices $2\times2$. The dimensions are equal, hence only zero acts there as zero. We consider the element
\[ P=\prod_{a=1}^N\tfrac12\,(1-J\,k_a) . \]
On the tensor product $P$ is the projection on $E$. In $V$ we have $-Jk_a\psi=-J^2\psi=\psi$, hence $P\psi=\psi$. Therefore for each $A$ in $\mathcal A$ the vector $A\psi=AP\psi$ depends only on $AP$, i.e., on $AE$. Then $AE\mapsto A\psi$ is a well defined linear map from the tensor product to $V$, it commutes with the motions, and by (S) it covers $V$, because $J\psi=k_1\psi$. The vectors that it sends to zero are a subspace preserved by all the matrices, and such a space is zero or everything. It is not everything because $\psi\neq0$. Hence the map is a bijection.
\end{proof}

For $N=1$ we find $\CC^2=\HH$, and $J$ is the multiplication by $k$ on the right, as in \cite{C39}. For $N=2$ we have eight real dimensions, and the pair is no more $\HH$, but two copies of it, $\HH+i\,\HH$. The entangled states come by themselves, because (S) asks also for the sums. In \cite{C39} we wrote that the tensor product must be added as an hypothesis, and that the superposition of two bodies must be assumed again. The second statement remains true. \emph{The first one is replaced by the request that the phase is one for all.}

\subsection{Can we ask less?} We could ask only that the vector $r^{(a)}_a\psi$ is the same for all the bodies, i.e., that a turn of one body is undone by the opposite turn of another one, without any $J$. \emph{This is not sufficient.} In the smallest pair every relation $M=g$ has this property with every pole, because $rg=g\,(\tilde grg)$. In the complex tensor product also the sum of ``all up'' and ``all down'' has it. What $J$ adds is the following. If a sum of products of motions sends $\psi$ to zero, then it does the same with $\psi$ turned around its pole. A relation does not satisfy it. The state $M=1$ is fixed when both the bodies make the motion $g$, but $M=k$ becomes $gk\tilde g$.

How much is lost without $J$? The proof above, with $k_1$ in the place of $J$ on $\psi$, shows that $V$ is the space \eqref{ten} divided by a real subspace that the motions preserve. If $N$ is odd the real algebra of the motions is made of matrices of quaternions, its smallest space has dimension $2^{N+1}$, and \eqref{ten} is the only case. If $N$ is even they are real matrices, and there is also a space with half of the dimension, as $\HH$ for $N=2$. But also for $N$ odd the motions do not say which $J$ is the phase. For three bodies there is another $J'$ that commutes with all the motions, and for it the sum of ``all up'' and ``all down'' satisfies (P). Hence $J$ must be given, and the measurements must respect it, as in \cite{Stu}.

\subsection{How important is that the phase is one?} If each body has its own phase, i.e., if in \eqref{phase} there are different maps $J_a$, the real sums can give a larger space. For two bodies the largest one is the real tensor product $\HH\otimes_\RR\HH$, with dimension $16$. There $J_1J_2$ commutes with everything, and its square is $1$. Hence the space is divided into two parts, that no motion mixes. In the first part $J_1=J_2$, and in the second one $J_1=-J_2$, i.e., the second body has the opposite phase. But we can reverse the pole of the second body, and also this part satisfies (P). The same holds for $N$ bodies. Each product $J_1J_a$ is conserved, there are at most $2^{N-1}$ parts, and each of them is again the space \eqref{ten}. \emph{Different phases do not give another kind of pair, but only a sum of usual ones, that no motion mixes.} Thus (P) asks two things, i.e., that each body has a phase that the motions do not see, and that the world is only one of these parts. We can say it with an image. \emph{The bodies are many, but their clock is one.}

\subsection{Why not other numbers?} We can ask the question in a different way. We keep the pair as in \eqref{pair}, but we allow $M$ to have coefficients in a commutative algebra $K$ over the real numbers, i.e., $M$ is in $\HH\otimes_\RR K$. In dimension two there are only three cases, i.e., the complex numbers, the \emph{split} numbers $a+bs$ with $s^2=1$, that are $\RR\oplus\RR$, and the \emph{dual} ones with $s^2=0$. The elements of $K$ commute with the motions, hence the phase $J$ can be the multiplication by an element $\lambda$ of $K$.

\begin{prop}[which numbers]\label{prop:K}
If there is an independent state in $\HH\otimes_\RR K$, with a phase in $K$, then $K$, or a quotient of $K$, contains a root of $-1$. In particular, if $K$ has dimension one there is none, and if it has dimension two, then $K=\CC$.
\end{prop}
\begin{proof}
Let $rM=\lambda M$ with $M\neq0$. Then $-M=r^2M=\lambda^2M$. The elements $x$ of $K$ with $xM=0$ are an ideal, different from $K$, and in the quotient $\lambda^2=-1$. The quotients of $\RR$ and of an algebra of dimension two, different from zero, are $\RR$ or the algebra itself, and $\RR$ does not contain a root of $-1$. An algebra of dimension two that contains it is $\CC$.
\end{proof}

The words ``with a phase in $K$'' are necessary. As a real space with motions $\HH\otimes_\RR K$ is always two copies of $\HH$, if $K$ has dimension two, and only the maps that we admit as phases are different. If we admit every map that commutes with the motions, a $J$ with $J^2=-1$ exists also there, i.e., we find the complex numbers again. The split numbers are interesting, because they seem to work. Indeed $\HH\otimes K$ is there the sum of two copies of $\HH$, and it has divisors of zero, i.e., $(x,0)(0,y)=0$. But a state of this type is only a relation in the first world and nothing in the second one, and no body has a pole. In Table \ref{tab:K} we compare the cases. \emph{It is not sufficient that a product can vanish. A pole asks for a turn, and a turn asks for a root of $-1$.}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lcccl@{}}
\toprule
numbers & dimension & zero divisors & independent bodies & what is a state\\
\midrule
real & $4$ & no & no & only a relation\\
\textbf{complex} & $8$ & yes & \textbf{yes} & relations and bodies\\
split, $s^2=1$ & $8$ & yes & no & a relation in each of two worlds\\
dual, $s^2=0$ & $8$ & yes & no & a relation and its small change\\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{\emph{The pair $\HH\otimes_\RR K$ with different numbers $K$. The dimension is the real one of the space of the states. If the phase is a number of $K$, only the complex numbers allow two bodies to be independent.}}\label{tab:K}
\end{table}

\section{A pair in one angle}
Now $V=\HH+i\,\HH$, and we write $M=p+iq$, where $p,q$ are quaternions and $i$ commutes with everything. The length is given by $|M|^2=|p|^2+|q|^2$. We consider the complex number
\begin{equation}\label{N} N(M)=M\tilde M=|p|^2-|q|^2+2i\,p\cdot q , \end{equation}
where the reversal acts on $p$ and on $q$. It does not change with the motions. If we write $M$ as a complex matrix $2\times2$, it is the determinant, and for a state of length one $|N|$ is known with the name of \emph{concurrence} \cite{HW,Woo}. The states where $N=0$ are the divisors of zero.

\begin{prop}[from the relation to the independence]\label{prop:one}
Each state of length one of the pair is
\begin{equation}\label{canon} M=e^{i\alpha}\,(\cos t+i\,\sin t\;r)\,g ,\qquad 0\leq t\leq\tfrac\pi4 , \end{equation}
where $g$ is a motion and $r$ is a pole. Moreover $|N(M)|=\cos2t$.
\begin{itemize}
\item[(i)] For $t=0$ the state is a motion with a phase. These are the states with $|N|=1$.
\item[(ii)] For $t=\frac\pi4$ the bodies are independent, and these are all the independent states. In other words, $M$ is independent if and only if $|p|=|q|$ and $p\cdot q=0$.
\end{itemize}
\end{prop}
\begin{proof}
If we multiply $M$ by $e^{-i\alpha}$ then $N$ is multiplied by $e^{-2i\alpha}$. Hence we can choose $\alpha$ such that $N$ is real and not negative, i.e., $p\cdot q=0$ and $|p|\geq|q|$. Since $|p|^2+|q|^2=1$ we can write $|p|=\cos t$ and $|q|=\sin t$. Let $g=p/|p|$. The quaternion $q\,\tilde g$ has no real part, because $p\cdot q=0$, and it is $\sin t\;r$. Then $N=\cos^2t-\sin^2t$, and (i) follows. For $t=\frac\pi4$ we have $-r\,(1+ir)=i\,(1+ir)$, hence the first body has the pole $-r$, and for the same reason the second one has a pole too. Conversely, let $rM=iM$ for a pole $r$. Then $N(M)=N(rM)=N(iM)=-N(M)$, hence $N(M)=0$ and $t=\frac\pi4$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{.94\textwidth}{!}{\begin{tikzpicture}\shade[ball color=blue!10,opacity=.45] (0.000,0.000) circle(0.800);\draw[gray!60] (0.000,0.000) circle(0.800);\draw[gray!65,line width=.35pt] (-0.325,-0.214)--(-0.260,-0.221);\draw[gray!65,line width=.35pt] (-0.260,-0.221)--(-0.194,-0.227);\draw[gray!65,line width=.35pt] (-0.194,-0.227)--(-0.125,-0.231);\draw[gray!65,line width=.35pt] (-0.125,-0.231)--(-0.056,-0.233);\draw[gray!65,line width=.35pt] (-0.056,-0.233)--(0.014,-0.234);\draw[gray!65,line width=.35pt] (0.014,-0.234)--(0.084,-0.233);\draw[gray!65,line width=.35pt] (0.084,-0.233)--(0.153,-0.230);\draw[gray!65,line width=.35pt] (0.153,-0.230)--(0.221,-0.225);\draw[gray!65,line width=.35pt] (0.221,-0.225)--(0.287,-0.218);\draw[gray!65,line width=.35pt] (0.287,-0.218)--(0.351,-0.210);\draw[gray!65,line width=.35pt] (0.351,-0.210)--(0.412,-0.200);\draw[gray!65,line width=.35pt] (0.412,-0.200)--(0.470,-0.189);\draw[gray!65,line width=.35pt] (0.470,-0.189)--(0.525,-0.177);\draw[gray!65,line width=.35pt] (0.525,-0.177)--(0.575,-0.162);\draw[gray!65,line width=.35pt] (0.575,-0.162)--(0.622,-0.147);\draw[gray!65,line width=.35pt] (0.622,-0.147)--(0.663,-0.131);\draw[gray!65,line width=.35pt] (0.663,-0.131)--(0.700,-0.113);\draw[gray!65,line width=.35pt] (0.700,-0.113)--(0.731,-0.095);\draw[gray!65,line width=.35pt] (0.731,-0.095)--(0.756,-0.076);\draw[gray!65,line width=.35pt] (0.756,-0.076)--(0.776,-0.057);\draw[gray!65,line width=.35pt] (0.776,-0.057)--(0.790,-0.037);\draw[gray!65,line width=.35pt] (0.790,-0.037)--(0.798,-0.016);\draw[gray!65,line width=.35pt] (0.798,-0.016)--(0.800,0.004);\draw[gray!28,line width=.35pt] (0.800,0.004)--(0.796,0.024);\draw[gray!28,line width=.35pt] (0.796,0.024)--(0.785,0.045);\draw[gray!28,line width=.35pt] (0.785,0.045)--(0.769,0.064);\draw[gray!28,line width=.35pt] (0.769,0.064)--(0.747,0.084);\draw[gray!28,line width=.35pt] (0.747,0.084)--(0.719,0.103);\draw[gray!28,line width=.35pt] (0.719,0.103)--(0.686,0.120);\draw[gray!28,line width=.35pt] (0.686,0.120)--(0.647,0.137);\draw[gray!28,line width=.35pt] (0.647,0.137)--(0.604,0.153);\draw[gray!28,line width=.35pt] (0.604,0.153)--(0.556,0.168);\draw[gray!28,line width=.35pt] (0.556,0.168)--(0.503,0.182);\draw[gray!28,line width=.35pt] (0.503,0.182)--(0.447,0.194);\draw[gray!28,line width=.35pt] (0.447,0.194)--(0.388,0.205);\draw[gray!28,line width=.35pt] (0.388,0.205)--(0.325,0.214);\draw[gray!28,line width=.35pt] (0.325,0.214)--(0.260,0.221);\draw[gray!28,line width=.35pt] (0.260,0.221)--(0.194,0.227);\draw[gray!28,line width=.35pt] (0.194,0.227)--(0.125,0.231);\draw[gray!28,line width=.35pt] (0.125,0.231)--(0.056,0.233);\draw[gray!28,line width=.35pt] (0.056,0.233)--(-0.014,0.234);\draw[gray!28,line width=.35pt] (-0.014,0.234)--(-0.084,0.233);\draw[gray!28,line width=.35pt] (-0.084,0.233)--(-0.153,0.230);\draw[gray!28,line width=.35pt] (-0.153,0.230)--(-0.221,0.225);\draw[gray!28,line width=.35pt] (-0.221,0.225)--(-0.287,0.218);\draw[gray!28,line width=.35pt] (-0.287,0.218)--(-0.351,0.210);\draw[gray!28,line width=.35pt] (-0.351,0.210)--(-0.412,0.200);\draw[gray!28,line width=.35pt] (-0.412,0.200)--(-0.470,0.189);\draw[gray!28,line width=.35pt] (-0.470,0.189)--(-0.525,0.177);\draw[gray!28,line width=.35pt] (-0.525,0.177)--(-0.575,0.162);\draw[gray!28,line width=.35pt] (-0.575,0.162)--(-0.622,0.147);\draw[gray!28,line width=.35pt] (-0.622,0.147)--(-0.663,0.131);\draw[gray!28,line width=.35pt] (-0.663,0.131)--(-0.700,0.113);\draw[gray!28,line width=.35pt] (-0.700,0.113)--(-0.731,0.095);\draw[gray!28,line width=.35pt] (-0.731,0.095)--(-0.756,0.076);\draw[gray!28,line width=.35pt] (-0.756,0.076)--(-0.776,0.057);\draw[gray!28,line width=.35pt] (-0.776,0.057)--(-0.790,0.037);\draw[gray!28,line width=.35pt] (-0.790,0.037)--(-0.798,0.016);\draw[gray!28,line width=.35pt] (-0.798,0.016)--(-0.800,-0.004);\draw[gray!65,line width=.35pt] (-0.800,-0.004)--(-0.796,-0.024);\draw[gray!65,line width=.35pt] (-0.796,-0.024)--(-0.785,-0.045);\draw[gray!65,line width=.35pt] (-0.785,-0.045)--(-0.769,-0.064);\draw[gray!65,line width=.35pt] (-0.769,-0.064)--(-0.747,-0.084);\draw[gray!65,line width=.35pt] (-0.747,-0.084)--(-0.719,-0.103);\draw[gray!65,line width=.35pt] (-0.719,-0.103)--(-0.686,-0.120);\draw[gray!65,line width=.35pt] (-0.686,-0.120)--(-0.647,-0.137);\draw[gray!65,line width=.35pt] (-0.647,-0.137)--(-0.604,-0.153);\draw[gray!65,line width=.35pt] (-0.604,-0.153)--(-0.556,-0.168);\draw[gray!65,line width=.35pt] (-0.556,-0.168)--(-0.503,-0.182);\draw[gray!65,line width=.35pt] (-0.503,-0.182)--(-0.447,-0.194);\draw[gray!65,line width=.35pt] (-0.447,-0.194)--(-0.388,-0.205);\draw[gray!65,line width=.35pt] (-0.388,-0.205)--(-0.325,-0.214);\fill (0.000,0.000) circle(.045);\node[font=\footnotesize] at (0.00,-1.02) {};\shade[ball color=blue!10,opacity=.45] (2.200,0.000) circle(0.800);\draw[gray!60] (2.200,0.000) circle(0.800);\draw[gray!65,line width=.35pt] (1.875,-0.214)--(1.940,-0.221);\draw[gray!65,line width=.35pt] (1.940,-0.221)--(2.006,-0.227);\draw[gray!65,line width=.35pt] (2.006,-0.227)--(2.075,-0.231);\draw[gray!65,line width=.35pt] (2.075,-0.231)--(2.144,-0.233);\draw[gray!65,line width=.35pt] (2.144,-0.233)--(2.214,-0.234);\draw[gray!65,line width=.35pt] (2.214,-0.234)--(2.284,-0.233);\draw[gray!65,line width=.35pt] (2.284,-0.233)--(2.353,-0.230);\draw[gray!65,line width=.35pt] (2.353,-0.230)--(2.421,-0.225);\draw[gray!65,line width=.35pt] (2.421,-0.225)--(2.487,-0.218);\draw[gray!65,line width=.35pt] (2.487,-0.218)--(2.551,-0.210);\draw[gray!65,line width=.35pt] (2.551,-0.210)--(2.612,-0.200);\draw[gray!65,line width=.35pt] (2.612,-0.200)--(2.670,-0.189);\draw[gray!65,line width=.35pt] (2.670,-0.189)--(2.725,-0.177);\draw[gray!65,line width=.35pt] (2.725,-0.177)--(2.775,-0.162);\draw[gray!65,line width=.35pt] (2.775,-0.162)--(2.822,-0.147);\draw[gray!65,line width=.35pt] (2.822,-0.147)--(2.863,-0.131);\draw[gray!65,line width=.35pt] (2.863,-0.131)--(2.900,-0.113);\draw[gray!65,line width=.35pt] (2.900,-0.113)--(2.931,-0.095);\draw[gray!65,line width=.35pt] (2.931,-0.095)--(2.956,-0.076);\draw[gray!65,line width=.35pt] (2.956,-0.076)--(2.976,-0.057);\draw[gray!65,line width=.35pt] (2.976,-0.057)--(2.990,-0.037);\draw[gray!65,line width=.35pt] (2.990,-0.037)--(2.998,-0.016);\draw[gray!65,line width=.35pt] (2.998,-0.016)--(3.000,0.004);\draw[gray!28,line width=.35pt] (3.000,0.004)--(2.996,0.024);\draw[gray!28,line width=.35pt] (2.996,0.024)--(2.985,0.045);\draw[gray!28,line width=.35pt] (2.985,0.045)--(2.969,0.064);\draw[gray!28,line width=.35pt] (2.969,0.064)--(2.947,0.084);\draw[gray!28,line width=.35pt] (2.947,0.084)--(2.919,0.103);\draw[gray!28,line width=.35pt] (2.919,0.103)--(2.886,0.120);\draw[gray!28,line width=.35pt] (2.886,0.120)--(2.847,0.137);\draw[gray!28,line width=.35pt] (2.847,0.137)--(2.804,0.153);\draw[gray!28,line width=.35pt] (2.804,0.153)--(2.756,0.168);\draw[gray!28,line width=.35pt] (2.756,0.168)--(2.703,0.182);\draw[gray!28,line width=.35pt] (2.703,0.182)--(2.647,0.194);\draw[gray!28,line width=.35pt] (2.647,0.194)--(2.588,0.205);\draw[gray!28,line width=.35pt] (2.588,0.205)--(2.525,0.214);\draw[gray!28,line width=.35pt] (2.525,0.214)--(2.460,0.221);\draw[gray!28,line width=.35pt] (2.460,0.221)--(2.394,0.227);\draw[gray!28,line width=.35pt] (2.394,0.227)--(2.325,0.231);\draw[gray!28,line width=.35pt] (2.325,0.231)--(2.256,0.233);\draw[gray!28,line width=.35pt] (2.256,0.233)--(2.186,0.234);\draw[gray!28,line width=.35pt] (2.186,0.234)--(2.116,0.233);\draw[gray!28,line width=.35pt] (2.116,0.233)--(2.047,0.230);\draw[gray!28,line width=.35pt] (2.047,0.230)--(1.979,0.225);\draw[gray!28,line width=.35pt] (1.979,0.225)--(1.913,0.218);\draw[gray!28,line width=.35pt] (1.913,0.218)--(1.849,0.210);\draw[gray!28,line width=.35pt] (1.849,0.210)--(1.788,0.200);\draw[gray!28,line width=.35pt] (1.788,0.200)--(1.730,0.189);\draw[gray!28,line width=.35pt] (1.730,0.189)--(1.675,0.177);\draw[gray!28,line width=.35pt] (1.675,0.177)--(1.625,0.162);\draw[gray!28,line width=.35pt] (1.625,0.162)--(1.578,0.147);\draw[gray!28,line width=.35pt] (1.578,0.147)--(1.537,0.131);\draw[gray!28,line width=.35pt] (1.537,0.131)--(1.500,0.113);\draw[gray!28,line width=.35pt] (1.500,0.113)--(1.469,0.095);\draw[gray!28,line width=.35pt] (1.469,0.095)--(1.444,0.076);\draw[gray!28,line width=.35pt] (1.444,0.076)--(1.424,0.057);\draw[gray!28,line width=.35pt] (1.424,0.057)--(1.410,0.037);\draw[gray!28,line width=.35pt] (1.410,0.037)--(1.402,0.016);\draw[gray!28,line width=.35pt] (1.402,0.016)--(1.400,-0.004);\draw[gray!65,line width=.35pt] (1.400,-0.004)--(1.404,-0.024);\draw[gray!65,line width=.35pt] (1.404,-0.024)--(1.415,-0.045);\draw[gray!65,line width=.35pt] (1.415,-0.045)--(1.431,-0.064);\draw[gray!65,line width=.35pt] (1.431,-0.064)--(1.453,-0.084);\draw[gray!65,line width=.35pt] (1.453,-0.084)--(1.481,-0.103);\draw[gray!65,line width=.35pt] (1.481,-0.103)--(1.514,-0.120);\draw[gray!65,line width=.35pt] (1.514,-0.120)--(1.553,-0.137);\draw[gray!65,line width=.35pt] (1.553,-0.137)--(1.596,-0.153);\draw[gray!65,line width=.35pt] (1.596,-0.153)--(1.644,-0.168);\draw[gray!65,line width=.35pt] (1.644,-0.168)--(1.697,-0.182);\draw[gray!65,line width=.35pt] (1.697,-0.182)--(1.753,-0.194);\draw[gray!65,line width=.35pt] (1.753,-0.194)--(1.812,-0.205);\draw[gray!65,line width=.35pt] (1.812,-0.205)--(1.875,-0.214);\fill (2.200,0.000) circle(.045);\node[font=\footnotesize] at (2.20,-1.02) {};\draw[<->,>=stealth,orange!85!black,line width=1.8pt] (0.55,.62) to[bend left=38] (1.65,.62);\node[font=\footnotesize,orange!70!black] at (1.10,1.28) {$g$};\node[align=center,font=\footnotesize] at (1.10,-1.45) {$t=0$, \ $|N|=1$\\only a relative motion};\shade[ball color=blue!10,opacity=.45] (5.100,0.000) circle(0.800);\draw[gray!60] (5.100,0.000) circle(0.800);\draw[gray!65,line width=.35pt] (4.775,-0.214)--(4.840,-0.221);\draw[gray!65,line width=.35pt] (4.840,-0.221)--(4.906,-0.227);\draw[gray!65,line width=.35pt] (4.906,-0.227)--(4.975,-0.231);\draw[gray!65,line width=.35pt] (4.975,-0.231)--(5.044,-0.233);\draw[gray!65,line width=.35pt] (5.044,-0.233)--(5.114,-0.234);\draw[gray!65,line width=.35pt] (5.114,-0.234)--(5.184,-0.233);\draw[gray!65,line width=.35pt] (5.184,-0.233)--(5.253,-0.230);\draw[gray!65,line width=.35pt] (5.253,-0.230)--(5.321,-0.225);\draw[gray!65,line width=.35pt] (5.321,-0.225)--(5.387,-0.218);\draw[gray!65,line width=.35pt] (5.387,-0.218)--(5.451,-0.210);\draw[gray!65,line width=.35pt] (5.451,-0.210)--(5.512,-0.200);\draw[gray!65,line width=.35pt] (5.512,-0.200)--(5.570,-0.189);\draw[gray!65,line width=.35pt] (5.570,-0.189)--(5.625,-0.177);\draw[gray!65,line width=.35pt] (5.625,-0.177)--(5.675,-0.162);\draw[gray!65,line width=.35pt] (5.675,-0.162)--(5.722,-0.147);\draw[gray!65,line width=.35pt] (5.722,-0.147)--(5.763,-0.131);\draw[gray!65,line width=.35pt] (5.763,-0.131)--(5.800,-0.113);\draw[gray!65,line width=.35pt] (5.800,-0.113)--(5.831,-0.095);\draw[gray!65,line width=.35pt] (5.831,-0.095)--(5.856,-0.076);\draw[gray!65,line width=.35pt] (5.856,-0.076)--(5.876,-0.057);\draw[gray!65,line width=.35pt] (5.876,-0.057)--(5.890,-0.037);\draw[gray!65,line width=.35pt] (5.890,-0.037)--(5.898,-0.016);\draw[gray!65,line width=.35pt] (5.898,-0.016)--(5.900,0.004);\draw[gray!28,line width=.35pt] (5.900,0.004)--(5.896,0.024);\draw[gray!28,line width=.35pt] (5.896,0.024)--(5.885,0.045);\draw[gray!28,line width=.35pt] (5.885,0.045)--(5.869,0.064);\draw[gray!28,line width=.35pt] (5.869,0.064)--(5.847,0.084);\draw[gray!28,line width=.35pt] (5.847,0.084)--(5.819,0.103);\draw[gray!28,line width=.35pt] (5.819,0.103)--(5.786,0.120);\draw[gray!28,line width=.35pt] (5.786,0.120)--(5.747,0.137);\draw[gray!28,line width=.35pt] (5.747,0.137)--(5.704,0.153);\draw[gray!28,line width=.35pt] (5.704,0.153)--(5.656,0.168);\draw[gray!28,line width=.35pt] (5.656,0.168)--(5.603,0.182);\draw[gray!28,line width=.35pt] (5.603,0.182)--(5.547,0.194);\draw[gray!28,line width=.35pt] (5.547,0.194)--(5.488,0.205);\draw[gray!28,line width=.35pt] (5.488,0.205)--(5.425,0.214);\draw[gray!28,line width=.35pt] (5.425,0.214)--(5.360,0.221);\draw[gray!28,line width=.35pt] (5.360,0.221)--(5.294,0.227);\draw[gray!28,line width=.35pt] (5.294,0.227)--(5.225,0.231);\draw[gray!28,line width=.35pt] (5.225,0.231)--(5.156,0.233);\draw[gray!28,line width=.35pt] (5.156,0.233)--(5.086,0.234);\draw[gray!28,line width=.35pt] (5.086,0.234)--(5.016,0.233);\draw[gray!28,line width=.35pt] (5.016,0.233)--(4.947,0.230);\draw[gray!28,line width=.35pt] (4.947,0.230)--(4.879,0.225);\draw[gray!28,line width=.35pt] (4.879,0.225)--(4.813,0.218);\draw[gray!28,line width=.35pt] (4.813,0.218)--(4.749,0.210);\draw[gray!28,line width=.35pt] (4.749,0.210)--(4.688,0.200);\draw[gray!28,line width=.35pt] (4.688,0.200)--(4.630,0.189);\draw[gray!28,line width=.35pt] (4.630,0.189)--(4.575,0.177);\draw[gray!28,line width=.35pt] (4.575,0.177)--(4.525,0.162);\draw[gray!28,line width=.35pt] (4.525,0.162)--(4.478,0.147);\draw[gray!28,line width=.35pt] (4.478,0.147)--(4.437,0.131);\draw[gray!28,line width=.35pt] (4.437,0.131)--(4.400,0.113);\draw[gray!28,line width=.35pt] (4.400,0.113)--(4.369,0.095);\draw[gray!28,line width=.35pt] (4.369,0.095)--(4.344,0.076);\draw[gray!28,line width=.35pt] (4.344,0.076)--(4.324,0.057);\draw[gray!28,line width=.35pt] (4.324,0.057)--(4.310,0.037);\draw[gray!28,line width=.35pt] (4.310,0.037)--(4.302,0.016);\draw[gray!28,line width=.35pt] (4.302,0.016)--(4.300,-0.004);\draw[gray!65,line width=.35pt] (4.300,-0.004)--(4.304,-0.024);\draw[gray!65,line width=.35pt] (4.304,-0.024)--(4.315,-0.045);\draw[gray!65,line width=.35pt] (4.315,-0.045)--(4.331,-0.064);\draw[gray!65,line width=.35pt] (4.331,-0.064)--(4.353,-0.084);\draw[gray!65,line width=.35pt] (4.353,-0.084)--(4.381,-0.103);\draw[gray!65,line width=.35pt] (4.381,-0.103)--(4.414,-0.120);\draw[gray!65,line width=.35pt] (4.414,-0.120)--(4.453,-0.137);\draw[gray!65,line width=.35pt] (4.453,-0.137)--(4.496,-0.153);\draw[gray!65,line width=.35pt] (4.496,-0.153)--(4.544,-0.168);\draw[gray!65,line width=.35pt] (4.544,-0.168)--(4.597,-0.182);\draw[gray!65,line width=.35pt] (4.597,-0.182)--(4.653,-0.194);\draw[gray!65,line width=.35pt] (4.653,-0.194)--(4.712,-0.205);\draw[gray!65,line width=.35pt] (4.712,-0.205)--(4.775,-0.214);\draw[->,>=stealth,line width=1.5pt,blue!70!black] (5.100,0.000)--(4.819,0.361);\node[font=\footnotesize] at (5.10,-1.02) {};\shade[ball color=blue!10,opacity=.45] (7.300,0.000) circle(0.800);\draw[gray!60] (7.300,0.000) circle(0.800);\draw[gray!65,line width=.35pt] (6.975,-0.214)--(7.040,-0.221);\draw[gray!65,line width=.35pt] (7.040,-0.221)--(7.106,-0.227);\draw[gray!65,line width=.35pt] (7.106,-0.227)--(7.175,-0.231);\draw[gray!65,line width=.35pt] (7.175,-0.231)--(7.244,-0.233);\draw[gray!65,line width=.35pt] (7.244,-0.233)--(7.314,-0.234);\draw[gray!65,line width=.35pt] (7.314,-0.234)--(7.384,-0.233);\draw[gray!65,line width=.35pt] (7.384,-0.233)--(7.453,-0.230);\draw[gray!65,line width=.35pt] (7.453,-0.230)--(7.521,-0.225);\draw[gray!65,line width=.35pt] (7.521,-0.225)--(7.587,-0.218);\draw[gray!65,line width=.35pt] (7.587,-0.218)--(7.651,-0.210);\draw[gray!65,line width=.35pt] (7.651,-0.210)--(7.712,-0.200);\draw[gray!65,line width=.35pt] (7.712,-0.200)--(7.770,-0.189);\draw[gray!65,line width=.35pt] (7.770,-0.189)--(7.825,-0.177);\draw[gray!65,line width=.35pt] (7.825,-0.177)--(7.875,-0.162);\draw[gray!65,line width=.35pt] (7.875,-0.162)--(7.922,-0.147);\draw[gray!65,line width=.35pt] (7.922,-0.147)--(7.963,-0.131);\draw[gray!65,line width=.35pt] (7.963,-0.131)--(8.000,-0.113);\draw[gray!65,line width=.35pt] (8.000,-0.113)--(8.031,-0.095);\draw[gray!65,line width=.35pt] (8.031,-0.095)--(8.056,-0.076);\draw[gray!65,line width=.35pt] (8.056,-0.076)--(8.076,-0.057);\draw[gray!65,line width=.35pt] (8.076,-0.057)--(8.090,-0.037);\draw[gray!65,line width=.35pt] (8.090,-0.037)--(8.098,-0.016);\draw[gray!65,line width=.35pt] (8.098,-0.016)--(8.100,0.004);\draw[gray!28,line width=.35pt] (8.100,0.004)--(8.096,0.024);\draw[gray!28,line width=.35pt] (8.096,0.024)--(8.085,0.045);\draw[gray!28,line width=.35pt] (8.085,0.045)--(8.069,0.064);\draw[gray!28,line width=.35pt] (8.069,0.064)--(8.047,0.084);\draw[gray!28,line width=.35pt] (8.047,0.084)--(8.019,0.103);\draw[gray!28,line width=.35pt] (8.019,0.103)--(7.986,0.120);\draw[gray!28,line width=.35pt] (7.986,0.120)--(7.947,0.137);\draw[gray!28,line width=.35pt] (7.947,0.137)--(7.904,0.153);\draw[gray!28,line width=.35pt] (7.904,0.153)--(7.856,0.168);\draw[gray!28,line width=.35pt] (7.856,0.168)--(7.803,0.182);\draw[gray!28,line width=.35pt] (7.803,0.182)--(7.747,0.194);\draw[gray!28,line width=.35pt] (7.747,0.194)--(7.688,0.205);\draw[gray!28,line width=.35pt] (7.688,0.205)--(7.625,0.214);\draw[gray!28,line width=.35pt] (7.625,0.214)--(7.560,0.221);\draw[gray!28,line width=.35pt] (7.560,0.221)--(7.494,0.227);\draw[gray!28,line width=.35pt] (7.494,0.227)--(7.425,0.231);\draw[gray!28,line width=.35pt] (7.425,0.231)--(7.356,0.233);\draw[gray!28,line width=.35pt] (7.356,0.233)--(7.286,0.234);\draw[gray!28,line width=.35pt] (7.286,0.234)--(7.216,0.233);\draw[gray!28,line width=.35pt] (7.216,0.233)--(7.147,0.230);\draw[gray!28,line width=.35pt] (7.147,0.230)--(7.079,0.225);\draw[gray!28,line width=.35pt] (7.079,0.225)--(7.013,0.218);\draw[gray!28,line width=.35pt] (7.013,0.218)--(6.949,0.210);\draw[gray!28,line width=.35pt] (6.949,0.210)--(6.888,0.200);\draw[gray!28,line width=.35pt] (6.888,0.200)--(6.830,0.189);\draw[gray!28,line width=.35pt] (6.830,0.189)--(6.775,0.177);\draw[gray!28,line width=.35pt] (6.775,0.177)--(6.725,0.162);\draw[gray!28,line width=.35pt] (6.725,0.162)--(6.678,0.147);\draw[gray!28,line width=.35pt] (6.678,0.147)--(6.637,0.131);\draw[gray!28,line width=.35pt] (6.637,0.131)--(6.600,0.113);\draw[gray!28,line width=.35pt] (6.600,0.113)--(6.569,0.095);\draw[gray!28,line width=.35pt] (6.569,0.095)--(6.544,0.076);\draw[gray!28,line width=.35pt] (6.544,0.076)--(6.524,0.057);\draw[gray!28,line width=.35pt] (6.524,0.057)--(6.510,0.037);\draw[gray!28,line width=.35pt] (6.510,0.037)--(6.502,0.016);\draw[gray!28,line width=.35pt] (6.502,0.016)--(6.500,-0.004);\draw[gray!65,line width=.35pt] (6.500,-0.004)--(6.504,-0.024);\draw[gray!65,line width=.35pt] (6.504,-0.024)--(6.515,-0.045);\draw[gray!65,line width=.35pt] (6.515,-0.045)--(6.531,-0.064);\draw[gray!65,line width=.35pt] (6.531,-0.064)--(6.553,-0.084);\draw[gray!65,line width=.35pt] (6.553,-0.084)--(6.581,-0.103);\draw[gray!65,line width=.35pt] (6.581,-0.103)--(6.614,-0.120);\draw[gray!65,line width=.35pt] (6.614,-0.120)--(6.653,-0.137);\draw[gray!65,line width=.35pt] (6.653,-0.137)--(6.696,-0.153);\draw[gray!65,line width=.35pt] (6.696,-0.153)--(6.744,-0.168);\draw[gray!65,line width=.35pt] (6.744,-0.168)--(6.797,-0.182);\draw[gray!65,line width=.35pt] (6.797,-0.182)--(6.853,-0.194);\draw[gray!65,line width=.35pt] (6.853,-0.194)--(6.912,-0.205);\draw[gray!65,line width=.35pt] (6.912,-0.205)--(6.975,-0.214);\draw[->,>=stealth,line width=1.5pt,red!75!black] (7.300,0.000)--(7.715,0.199);\node[font=\footnotesize] at (7.30,-1.02) {};\draw[<->,>=stealth,orange!85!black,line width=0.8pt] (5.65,.62) to[bend left=38] (6.75,.62);\node[font=\footnotesize,orange!70!black] at (6.20,1.28) {$g$};\node[align=center,font=\footnotesize] at (6.20,-1.45) {$0<t<\frac\pi4$, \ $|N|=\cos2t$\\something of both};\shade[ball color=blue!10,opacity=.45] (10.200,0.000) circle(0.800);\draw[gray!60] (10.200,0.000) circle(0.800);\draw[gray!65,line width=.35pt] (9.875,-0.214)--(9.940,-0.221);\draw[gray!65,line width=.35pt] (9.940,-0.221)--(10.006,-0.227);\draw[gray!65,line width=.35pt] (10.006,-0.227)--(10.075,-0.231);\draw[gray!65,line width=.35pt] (10.075,-0.231)--(10.144,-0.233);\draw[gray!65,line width=.35pt] (10.144,-0.233)--(10.214,-0.234);\draw[gray!65,line width=.35pt] (10.214,-0.234)--(10.284,-0.233);\draw[gray!65,line width=.35pt] (10.284,-0.233)--(10.353,-0.230);\draw[gray!65,line width=.35pt] (10.353,-0.230)--(10.421,-0.225);\draw[gray!65,line width=.35pt] (10.421,-0.225)--(10.487,-0.218);\draw[gray!65,line width=.35pt] (10.487,-0.218)--(10.551,-0.210);\draw[gray!65,line width=.35pt] (10.551,-0.210)--(10.612,-0.200);\draw[gray!65,line width=.35pt] (10.612,-0.200)--(10.670,-0.189);\draw[gray!65,line width=.35pt] (10.670,-0.189)--(10.725,-0.177);\draw[gray!65,line width=.35pt] (10.725,-0.177)--(10.775,-0.162);\draw[gray!65,line width=.35pt] (10.775,-0.162)--(10.822,-0.147);\draw[gray!65,line width=.35pt] (10.822,-0.147)--(10.863,-0.131);\draw[gray!65,line width=.35pt] (10.863,-0.131)--(10.900,-0.113);\draw[gray!65,line width=.35pt] (10.900,-0.113)--(10.931,-0.095);\draw[gray!65,line width=.35pt] (10.931,-0.095)--(10.956,-0.076);\draw[gray!65,line width=.35pt] (10.956,-0.076)--(10.976,-0.057);\draw[gray!65,line width=.35pt] (10.976,-0.057)--(10.990,-0.037);\draw[gray!65,line width=.35pt] (10.990,-0.037)--(10.998,-0.016);\draw[gray!65,line width=.35pt] (10.998,-0.016)--(11.000,0.004);\draw[gray!28,line width=.35pt] (11.000,0.004)--(10.996,0.024);\draw[gray!28,line width=.35pt] (10.996,0.024)--(10.985,0.045);\draw[gray!28,line width=.35pt] (10.985,0.045)--(10.969,0.064);\draw[gray!28,line width=.35pt] (10.969,0.064)--(10.947,0.084);\draw[gray!28,line width=.35pt] (10.947,0.084)--(10.919,0.103);\draw[gray!28,line width=.35pt] (10.919,0.103)--(10.886,0.120);\draw[gray!28,line width=.35pt] (10.886,0.120)--(10.847,0.137);\draw[gray!28,line width=.35pt] (10.847,0.137)--(10.804,0.153);\draw[gray!28,line width=.35pt] (10.804,0.153)--(10.756,0.168);\draw[gray!28,line width=.35pt] (10.756,0.168)--(10.703,0.182);\draw[gray!28,line width=.35pt] (10.703,0.182)--(10.647,0.194);\draw[gray!28,line width=.35pt] (10.647,0.194)--(10.588,0.205);\draw[gray!28,line width=.35pt] (10.588,0.205)--(10.525,0.214);\draw[gray!28,line width=.35pt] (10.525,0.214)--(10.460,0.221);\draw[gray!28,line width=.35pt] (10.460,0.221)--(10.394,0.227);\draw[gray!28,line width=.35pt] (10.394,0.227)--(10.325,0.231);\draw[gray!28,line width=.35pt] (10.325,0.231)--(10.256,0.233);\draw[gray!28,line width=.35pt] (10.256,0.233)--(10.186,0.234);\draw[gray!28,line width=.35pt] (10.186,0.234)--(10.116,0.233);\draw[gray!28,line width=.35pt] (10.116,0.233)--(10.047,0.230);\draw[gray!28,line width=.35pt] (10.047,0.230)--(9.979,0.225);\draw[gray!28,line width=.35pt] (9.979,0.225)--(9.913,0.218);\draw[gray!28,line width=.35pt] (9.913,0.218)--(9.849,0.210);\draw[gray!28,line width=.35pt] (9.849,0.210)--(9.788,0.200);\draw[gray!28,line width=.35pt] (9.788,0.200)--(9.730,0.189);\draw[gray!28,line width=.35pt] (9.730,0.189)--(9.675,0.177);\draw[gray!28,line width=.35pt] (9.675,0.177)--(9.625,0.162);\draw[gray!28,line width=.35pt] (9.625,0.162)--(9.578,0.147);\draw[gray!28,line width=.35pt] (9.578,0.147)--(9.537,0.131);\draw[gray!28,line width=.35pt] (9.537,0.131)--(9.500,0.113);\draw[gray!28,line width=.35pt] (9.500,0.113)--(9.469,0.095);\draw[gray!28,line width=.35pt] (9.469,0.095)--(9.444,0.076);\draw[gray!28,line width=.35pt] (9.444,0.076)--(9.424,0.057);\draw[gray!28,line width=.35pt] (9.424,0.057)--(9.410,0.037);\draw[gray!28,line width=.35pt] (9.410,0.037)--(9.402,0.016);\draw[gray!28,line width=.35pt] (9.402,0.016)--(9.400,-0.004);\draw[gray!65,line width=.35pt] (9.400,-0.004)--(9.404,-0.024);\draw[gray!65,line width=.35pt] (9.404,-0.024)--(9.415,-0.045);\draw[gray!65,line width=.35pt] (9.415,-0.045)--(9.431,-0.064);\draw[gray!65,line width=.35pt] (9.431,-0.064)--(9.453,-0.084);\draw[gray!65,line width=.35pt] (9.453,-0.084)--(9.481,-0.103);\draw[gray!65,line width=.35pt] (9.481,-0.103)--(9.514,-0.120);\draw[gray!65,line width=.35pt] (9.514,-0.120)--(9.553,-0.137);\draw[gray!65,line width=.35pt] (9.553,-0.137)--(9.596,-0.153);\draw[gray!65,line width=.35pt] (9.596,-0.153)--(9.644,-0.168);\draw[gray!65,line width=.35pt] (9.644,-0.168)--(9.697,-0.182);\draw[gray!65,line width=.35pt] (9.697,-0.182)--(9.753,-0.194);\draw[gray!65,line width=.35pt] (9.753,-0.194)--(9.812,-0.205);\draw[gray!65,line width=.35pt] (9.812,-0.205)--(9.875,-0.214);\draw[->,>=stealth,line width=1.5pt,blue!70!black] (10.200,0.000)--(9.732,0.602);\node[font=\footnotesize] at (10.20,-1.02) {};\shade[ball color=blue!10,opacity=.45] (12.400,0.000) circle(0.800);\draw[gray!60] (12.400,0.000) circle(0.800);\draw[gray!65,line width=.35pt] (12.075,-0.214)--(12.140,-0.221);\draw[gray!65,line width=.35pt] (12.140,-0.221)--(12.206,-0.227);\draw[gray!65,line width=.35pt] (12.206,-0.227)--(12.275,-0.231);\draw[gray!65,line width=.35pt] (12.275,-0.231)--(12.344,-0.233);\draw[gray!65,line width=.35pt] (12.344,-0.233)--(12.414,-0.234);\draw[gray!65,line width=.35pt] (12.414,-0.234)--(12.484,-0.233);\draw[gray!65,line width=.35pt] (12.484,-0.233)--(12.553,-0.230);\draw[gray!65,line width=.35pt] (12.553,-0.230)--(12.621,-0.225);\draw[gray!65,line width=.35pt] (12.621,-0.225)--(12.687,-0.218);\draw[gray!65,line width=.35pt] (12.687,-0.218)--(12.751,-0.210);\draw[gray!65,line width=.35pt] (12.751,-0.210)--(12.812,-0.200);\draw[gray!65,line width=.35pt] (12.812,-0.200)--(12.870,-0.189);\draw[gray!65,line width=.35pt] (12.870,-0.189)--(12.925,-0.177);\draw[gray!65,line width=.35pt] (12.925,-0.177)--(12.975,-0.162);\draw[gray!65,line width=.35pt] (12.975,-0.162)--(13.022,-0.147);\draw[gray!65,line width=.35pt] (13.022,-0.147)--(13.063,-0.131);\draw[gray!65,line width=.35pt] (13.063,-0.131)--(13.100,-0.113);\draw[gray!65,line width=.35pt] (13.100,-0.113)--(13.131,-0.095);\draw[gray!65,line width=.35pt] (13.131,-0.095)--(13.156,-0.076);\draw[gray!65,line width=.35pt] (13.156,-0.076)--(13.176,-0.057);\draw[gray!65,line width=.35pt] (13.176,-0.057)--(13.190,-0.037);\draw[gray!65,line width=.35pt] (13.190,-0.037)--(13.198,-0.016);\draw[gray!65,line width=.35pt] (13.198,-0.016)--(13.200,0.004);\draw[gray!28,line width=.35pt] (13.200,0.004)--(13.196,0.024);\draw[gray!28,line width=.35pt] (13.196,0.024)--(13.185,0.045);\draw[gray!28,line width=.35pt] (13.185,0.045)--(13.169,0.064);\draw[gray!28,line width=.35pt] (13.169,0.064)--(13.147,0.084);\draw[gray!28,line width=.35pt] (13.147,0.084)--(13.119,0.103);\draw[gray!28,line width=.35pt] (13.119,0.103)--(13.086,0.120);\draw[gray!28,line width=.35pt] (13.086,0.120)--(13.047,0.137);\draw[gray!28,line width=.35pt] (13.047,0.137)--(13.004,0.153);\draw[gray!28,line width=.35pt] (13.004,0.153)--(12.956,0.168);\draw[gray!28,line width=.35pt] (12.956,0.168)--(12.903,0.182);\draw[gray!28,line width=.35pt] (12.903,0.182)--(12.847,0.194);\draw[gray!28,line width=.35pt] (12.847,0.194)--(12.788,0.205);\draw[gray!28,line width=.35pt] (12.788,0.205)--(12.725,0.214);\draw[gray!28,line width=.35pt] (12.725,0.214)--(12.660,0.221);\draw[gray!28,line width=.35pt] (12.660,0.221)--(12.594,0.227);\draw[gray!28,line width=.35pt] (12.594,0.227)--(12.525,0.231);\draw[gray!28,line width=.35pt] (12.525,0.231)--(12.456,0.233);\draw[gray!28,line width=.35pt] (12.456,0.233)--(12.386,0.234);\draw[gray!28,line width=.35pt] (12.386,0.234)--(12.316,0.233);\draw[gray!28,line width=.35pt] (12.316,0.233)--(12.247,0.230);\draw[gray!28,line width=.35pt] (12.247,0.230)--(12.179,0.225);\draw[gray!28,line width=.35pt] (12.179,0.225)--(12.113,0.218);\draw[gray!28,line width=.35pt] (12.113,0.218)--(12.049,0.210);\draw[gray!28,line width=.35pt] (12.049,0.210)--(11.988,0.200);\draw[gray!28,line width=.35pt] (11.988,0.200)--(11.930,0.189);\draw[gray!28,line width=.35pt] (11.930,0.189)--(11.875,0.177);\draw[gray!28,line width=.35pt] (11.875,0.177)--(11.825,0.162);\draw[gray!28,line width=.35pt] (11.825,0.162)--(11.778,0.147);\draw[gray!28,line width=.35pt] (11.778,0.147)--(11.737,0.131);\draw[gray!28,line width=.35pt] (11.737,0.131)--(11.700,0.113);\draw[gray!28,line width=.35pt] (11.700,0.113)--(11.669,0.095);\draw[gray!28,line width=.35pt] (11.669,0.095)--(11.644,0.076);\draw[gray!28,line width=.35pt] (11.644,0.076)--(11.624,0.057);\draw[gray!28,line width=.35pt] (11.624,0.057)--(11.610,0.037);\draw[gray!28,line width=.35pt] (11.610,0.037)--(11.602,0.016);\draw[gray!28,line width=.35pt] (11.602,0.016)--(11.600,-0.004);\draw[gray!65,line width=.35pt] (11.600,-0.004)--(11.604,-0.024);\draw[gray!65,line width=.35pt] (11.604,-0.024)--(11.615,-0.045);\draw[gray!65,line width=.35pt] (11.615,-0.045)--(11.631,-0.064);\draw[gray!65,line width=.35pt] (11.631,-0.064)--(11.653,-0.084);\draw[gray!65,line width=.35pt] (11.653,-0.084)--(11.681,-0.103);\draw[gray!65,line width=.35pt] (11.681,-0.103)--(11.714,-0.120);\draw[gray!65,line width=.35pt] (11.714,-0.120)--(11.753,-0.137);\draw[gray!65,line width=.35pt] (11.753,-0.137)--(11.796,-0.153);\draw[gray!65,line width=.35pt] (11.796,-0.153)--(11.844,-0.168);\draw[gray!65,line width=.35pt] (11.844,-0.168)--(11.897,-0.182);\draw[gray!65,line width=.35pt] (11.897,-0.182)--(11.953,-0.194);\draw[gray!65,line width=.35pt] (11.953,-0.194)--(12.012,-0.205);\draw[gray!65,line width=.35pt] (12.012,-0.205)--(12.075,-0.214);\draw[->,>=stealth,line width=1.5pt,red!75!black] (12.400,0.000)--(13.092,0.331);\node[font=\footnotesize] at (12.40,-1.02) {};\node[align=center,font=\footnotesize] at (11.30,-1.45) {$t=\frac\pi4$, \ $|N|=0$\\two independent bodies};\end{tikzpicture}}
\caption{\emph{The states of a pair, from left to right. At the beginning there is a relative motion, and no body has a direction. At the end each body has its pole, and there is no relation. The length of the arrows is $\sin2t$.}}\label{fig:pair}
\end{figure}

In Fig.~\ref{fig:pair} we see the meaning. What remains of the first body, if we forget the second one, is given by the product
\begin{equation}\label{X} M\,M^\dagger=1+\sin2t\;i\,r , \end{equation}
where $\dagger$ is the reversal together with $i\mapsto-i$. It shows the pole $-r$ of the first body, with the length $\sin2t$. Hence \emph{the direction that a body loses is what the pair gains as a relation}, i.e., $\sin^2 2t+|N|^2=1$. This formula is well known. We like it because it says that the dancers of the introduction are the two ends of one line.

\section{The motions of the tetrahedron as pairs}
Each motion is a state of the pair. Which states are the $24$ motions of the tetrahedron, i.e., $\pm1,\pm i,\pm j,\pm k$ and $\frac12(\pm1\pm i\pm j\pm k)$? In this section $i,j,k$ are quaternions, and we do not need the other imaginary unit. The first four, up to the sign, are the identity and the three half turns, and they are the states of Bell. For two states $u,v$ that are motions the square of the projection is $p=(u\cdot v)^2$.

\begin{thm}[three facts on the tetrahedron]\label{thm:tet}
We consider the motions of the tetrahedron as states and as operations on a pair.
\begin{itemize}
\item[(i)] The $24$ motions are twelve states of the pair, i.e., three orthogonal frames of four states. Two states of different frames have $p=\frac14$.
\item[(ii)] In the teleportation of a spin with the pair $M=1$ the four results are $1,i,j,k$, each one with probability $\frac14$. The spin arrives moved by the corresponding motion, and it is sufficient to undo it.
\item[(iii)] If we apply to both the bodies of a pair the same motion, chosen at random among the twelve rotations of the tetrahedron, only the weight $F$ of the state $1$ is conserved, and the rest is distributed in equal parts on $i,j,k$.
\end{itemize}
\end{thm}
\begin{proof}
(i) The motions $\pm1,\pm i,\pm j,\pm k$ are a group, and the $24$ are divided into three classes with respect to it. Each class is a frame with the signs, because the multiplication by a motion is a rotation of $\RR^4$. A motion of one class and a motion of another one differ by an element $\frac12(\pm1\pm i\pm j\pm k)$, hence $u\cdot v=\pm\frac12$.

(ii) It is the protocol of \cite{Tel}. A spin in the state $\varphi$ and its partner are found in the relation $u$, and the partner had the relation $1$ with the third spin. The relations are composed as motions, hence the third spin is in the state $\varphi$ moved by $\tilde u$ or by $u$, according to the conventions, that for a half turn differ by the sign. The four results have the same probability because the partner has no direction of its own.

(iii) The two bodies are moved together, hence $M\mapsto gM\tilde g$. The state $1$ is fixed, and $i,j,k$ are rotated as the three axes of space. For the rotations of the tetrahedron the axes are an irreducible space, also with complex coefficients. By the lemma of Schur the average is a number on it, and it does not mix it with the state $1$.
\end{proof}

The point (iii) was found by Bennett, DiVincenzo, Smolin and Wootters \cite{BDSW} in order to purify pairs of particles, and it is a beautiful page of physics. They say that the simplest object with the symmetry of a cubic crystal is the tetrahedron, that for the same reason such a crystal has the same optical properties in all directions, and that the twelve operations are both necessary and sufficient. For a group it is easy to see it. The average leaves only two numbers if and only if the rotations do not preserve a line, also a complex one, and the finite groups of this type are the ones of the tetrahedron, of the cube and of the icosahedron, with $12$, $24$ and $60$ rotations. In our series the same argument appears for the light, that remains round if the motions of the tetrahedron are a symmetry \cite{C37}. We did not know that it was already used for the pairs.

About (i), the three frames are known as three mutually unbiased bases of the pair. In the crystal of the integer quaternions they are the three classes of neighbours. Indeed, if we identify two quaternions of the ring of Hurwitz when they differ by a multiple of $1+i$, there are four classes, and they are the field with four elements $0,1,\omega,\omega^2$, that is used also in \cite{C30}. The states of Bell are all in the class $1$, and the other two frames are in $\omega$ and $\omega^2$. So the four states of Bell are not the four elements of the field. What is true is that the identity and the three half turns, as motions, exchange the four corners of the tetrahedron as the sums $z\mapsto z+b$ of the field.

\section{The corners against the edges}
\subsection{An inequality for the tetrahedron} Until now we have used only relations between states. Is there an experiment where the tetrahedron is seen? The pair is in the state $1$. We ask to the first body ``are you up or down?'' along an axis $a$, and to the second one along an axis $b$. The answers are $\pm1$. The quantum theory says that the mean of the product is
\begin{equation}\label{E} E(a,b)=-a\cdot b . \end{equation}
We take the rule of the probabilities from quantum mechanics, since we do not derive it. Let us choose for the first body the four corners of the tetrahedron, $\frac1{\sqrt3}(1,1,1)$, $\frac1{\sqrt3}(1,-1,-1)$, $\frac1{\sqrt3}(-1,1,-1)$, $\frac1{\sqrt3}(-1,-1,1)$, and for the second one the axes $x,y,z$, that pass through the middle points of opposite edges (Fig.~\ref{fig:bell}). Let $s_{ce}=\pm1$ be the sign of the component $e$ of the corner $c$, and
\begin{equation}\label{S} S=-\sum_{c}\sum_{e}s_{ce}\,E(c,e) . \end{equation}

\begin{prop}[Gisin's elegant inequality]\label{prop:bell}
If the answers of each body are fixed in advance and do not depend on the question to the other one, then $S\leq6$. For the pair in the state $1$ we have $S=4\sqrt3\approx6.93$, and with three arbitrary axes for the second body and four for the first one the pair in this state cannot give more.
\end{prop}
\begin{proof}
Let $b_1,b_2,b_3$ be the answers of the second body, with the global sign changed. The best answers of the first one give $\sum_c|\sum_es_{ce}b_e|$. For $b=(1,1,1)$ the four numbers are $3,1,1,1$, and for the other choices they are the same in a different order. The sum is $6$, and a mixture of fixed answers cannot give more. For the pair each of the twelve terms is $\frac1{\sqrt3}$. In general, if the axes of the second body are the unit vectors $b_e$, then
\[ S\leq\sum_c\Bigl|\sum_es_{ce}b_e\Bigr|\leq\sqrt{4\sum_c\Bigl|\sum_es_{ce}b_e\Bigr|^2}=\sqrt{4\cdot4\cdot3}=4\sqrt3 , \]
because $\sum_cs_{ce}s_{cf}=0$ for $e\neq f$, and the mixed terms cancel.
\end{proof}

The inequality was found by Gisin \cite{Gis}, who called it elegant. The number $4\sqrt3$ is the maximum also among all the states of quantum mechanics. The proof is the same, with the observables of the second body in the place of the vectors $b_e$, because their squares are $1$ and the mixed terms cancel in the same way, see also \cite{APVW,And}. Tavakoli and Gisin \cite{TG} have written inequalities for all the Platonic solids, where the axes point to the vertices. The elegant one was tested by Smania et al. \cite{Sma} with pairs of photons. The result is
\begin{equation}\label{exp} S=6.909\pm0.007 , \end{equation}
well above $6$ and near to $6.928$. We do not say that nature contains a tetrahedron because of this. The axes are chosen by the experimenter. But we like to stress what the choice is. In \cite{C39} we have seen that the $24$ motions of the tetrahedron, as states of one spin, are four magic states if the axis is at a corner, and six stabiliser states if the axis is at an edge. \emph{In this experiment the first body is asked in one way and the second one in the other.}

\begin{figure}[t]
\centering
\resizebox{.72\textwidth}{!}{\begin{tikzpicture}\shade[ball color=blue!10,opacity=.45] (0.000,0.000) circle(1.750);\draw[gray!60] (0.000,0.000) circle(1.750);\draw[gray!65,line width=.35pt] (-0.712,-0.467)--(-0.570,-0.484);\draw[gray!65,line width=.35pt] (-0.570,-0.484)--(-0.423,-0.496);\draw[gray!65,line width=.35pt] (-0.423,-0.496)--(-0.274,-0.505);\draw[gray!65,line width=.35pt] (-0.274,-0.505)--(-0.122,-0.510);\draw[gray!65,line width=.35pt] (-0.122,-0.510)--(0.031,-0.512);\draw[gray!65,line width=.35pt] (0.031,-0.512)--(0.183,-0.509);\draw[gray!65,line width=.35pt] (0.183,-0.509)--(0.334,-0.502);\draw[gray!65,line width=.35pt] (0.334,-0.502)--(0.482,-0.492);\draw[gray!65,line width=.35pt] (0.482,-0.492)--(0.627,-0.478);\draw[gray!65,line width=.35pt] (0.627,-0.478)--(0.767,-0.460);\draw[gray!65,line width=.35pt] (0.767,-0.460)--(0.901,-0.439);\draw[gray!65,line width=.35pt] (0.901,-0.439)--(1.029,-0.414);\draw[gray!65,line width=.35pt] (1.029,-0.414)--(1.148,-0.386);\draw[gray!65,line width=.35pt] (1.148,-0.386)--(1.259,-0.355);\draw[gray!65,line width=.35pt] (1.259,-0.355)--(1.360,-0.322);\draw[gray!65,line width=.35pt] (1.360,-0.322)--(1.451,-0.286);\draw[gray!65,line width=.35pt] (1.451,-0.286)--(1.531,-0.248);\draw[gray!65,line width=.35pt] (1.531,-0.248)--(1.599,-0.208);\draw[gray!65,line width=.35pt] (1.599,-0.208)--(1.655,-0.167);\draw[gray!65,line width=.35pt] (1.655,-0.167)--(1.698,-0.124);\draw[gray!65,line width=.35pt] (1.698,-0.124)--(1.728,-0.080);\draw[gray!65,line width=.35pt] (1.728,-0.080)--(1.746,-0.036);\draw[gray!65,line width=.35pt] (1.746,-0.036)--(1.750,0.009);\draw[gray!28,line width=.35pt] (1.750,0.009)--(1.740,0.053);\draw[gray!28,line width=.35pt] (1.740,0.053)--(1.718,0.098);\draw[gray!28,line width=.35pt] (1.718,0.098)--(1.682,0.141);\draw[gray!28,line width=.35pt] (1.682,0.141)--(1.634,0.183);\draw[gray!28,line width=.35pt] (1.634,0.183)--(1.573,0.224);\draw[gray!28,line width=.35pt] (1.573,0.224)--(1.500,0.264);\draw[gray!28,line width=.35pt] (1.500,0.264)--(1.416,0.301);\draw[gray!28,line width=.35pt] (1.416,0.301)--(1.321,0.336);\draw[gray!28,line width=.35pt] (1.321,0.336)--(1.216,0.368);\draw[gray!28,line width=.35pt] (1.216,0.368)--(1.101,0.398);\draw[gray!28,line width=.35pt] (1.101,0.398)--(0.979,0.424);\draw[gray!28,line width=.35pt] (0.979,0.424)--(0.848,0.447);\draw[gray!28,line width=.35pt] (0.848,0.447)--(0.712,0.467);\draw[gray!28,line width=.35pt] (0.712,0.467)--(0.570,0.484);\draw[gray!28,line width=.35pt] (0.570,0.484)--(0.423,0.496);\draw[gray!28,line width=.35pt] (0.423,0.496)--(0.274,0.505);\draw[gray!28,line width=.35pt] (0.274,0.505)--(0.122,0.510);\draw[gray!28,line width=.35pt] (0.122,0.510)--(-0.031,0.512);\draw[gray!28,line width=.35pt] (-0.031,0.512)--(-0.183,0.509);\draw[gray!28,line width=.35pt] (-0.183,0.509)--(-0.334,0.502);\draw[gray!28,line width=.35pt] (-0.334,0.502)--(-0.482,0.492);\draw[gray!28,line width=.35pt] (-0.482,0.492)--(-0.627,0.478);\draw[gray!28,line width=.35pt] (-0.627,0.478)--(-0.767,0.460);\draw[gray!28,line width=.35pt] (-0.767,0.460)--(-0.901,0.439);\draw[gray!28,line width=.35pt] (-0.901,0.439)--(-1.029,0.414);\draw[gray!28,line width=.35pt] (-1.029,0.414)--(-1.148,0.386);\draw[gray!28,line width=.35pt] (-1.148,0.386)--(-1.259,0.355);\draw[gray!28,line width=.35pt] (-1.259,0.355)--(-1.360,0.322);\draw[gray!28,line width=.35pt] (-1.360,0.322)--(-1.451,0.286);\draw[gray!28,line width=.35pt] (-1.451,0.286)--(-1.531,0.248);\draw[gray!28,line width=.35pt] (-1.531,0.248)--(-1.599,0.208);\draw[gray!28,line width=.35pt] (-1.599,0.208)--(-1.655,0.167);\draw[gray!28,line width=.35pt] (-1.655,0.167)--(-1.698,0.124);\draw[gray!28,line width=.35pt] (-1.698,0.124)--(-1.728,0.080);\draw[gray!28,line width=.35pt] (-1.728,0.080)--(-1.746,0.036);\draw[gray!28,line width=.35pt] (-1.746,0.036)--(-1.750,-0.009);\draw[gray!65,line width=.35pt] (-1.750,-0.009)--(-1.740,-0.053);\draw[gray!65,line width=.35pt] (-1.740,-0.053)--(-1.718,-0.098);\draw[gray!65,line width=.35pt] (-1.718,-0.098)--(-1.682,-0.141);\draw[gray!65,line width=.35pt] (-1.682,-0.141)--(-1.634,-0.183);\draw[gray!65,line width=.35pt] (-1.634,-0.183)--(-1.573,-0.224);\draw[gray!65,line width=.35pt] (-1.573,-0.224)--(-1.500,-0.264);\draw[gray!65,line width=.35pt] (-1.500,-0.264)--(-1.416,-0.301);\draw[gray!65,line width=.35pt] (-1.416,-0.301)--(-1.321,-0.336);\draw[gray!65,line width=.35pt] (-1.321,-0.336)--(-1.216,-0.368);\draw[gray!65,line width=.35pt] (-1.216,-0.368)--(-1.101,-0.398);\draw[gray!65,line width=.35pt] (-1.101,-0.398)--(-0.979,-0.424);\draw[gray!65,line width=.35pt] (-0.979,-0.424)--(-0.848,-0.447);\draw[gray!65,line width=.35pt] (-0.848,-0.447)--(-0.712,-0.467);\draw[red!45,line width=.6pt,dashed] (-0.512,1.356)--(1.334,-0.817);\draw[red!45,line width=.6pt,dashed] (-0.512,1.356)--(-1.334,-1.116);\draw[red!45,line width=.6pt,dashed] (1.334,-0.817)--(-1.334,-1.116);\draw[red!85!black,line width=1.1pt] (-0.512,1.356)--(0.512,0.576);\draw[red!85!black,line width=1.1pt] (1.334,-0.817)--(0.512,0.576);\draw[red!85!black,line width=1.1pt] (-1.334,-1.116)--(0.512,0.576);\shade[ball color=red] (-0.512,1.356) circle(.12);\shade[ball color=red] (1.334,-0.817) circle(.12);\shade[ball color=red] (-1.334,-1.116) circle(.12);\shade[ball color=red] (0.512,0.576) circle(.12);\shade[ball color=blue!10,opacity=.45] (6.200,0.000) circle(1.750);\draw[gray!60] (6.200,0.000) circle(1.750);\draw[gray!65,line width=.35pt] (5.488,-0.467)--(5.630,-0.484);\draw[gray!65,line width=.35pt] (5.630,-0.484)--(5.777,-0.496);\draw[gray!65,line width=.35pt] (5.777,-0.496)--(5.926,-0.505);\draw[gray!65,line width=.35pt] (5.926,-0.505)--(6.078,-0.510);\draw[gray!65,line width=.35pt] (6.078,-0.510)--(6.231,-0.512);\draw[gray!65,line width=.35pt] (6.231,-0.512)--(6.383,-0.509);\draw[gray!65,line width=.35pt] (6.383,-0.509)--(6.534,-0.502);\draw[gray!65,line width=.35pt] (6.534,-0.502)--(6.682,-0.492);\draw[gray!65,line width=.35pt] (6.682,-0.492)--(6.827,-0.478);\draw[gray!65,line width=.35pt] (6.827,-0.478)--(6.967,-0.460);\draw[gray!65,line width=.35pt] (6.967,-0.460)--(7.101,-0.439);\draw[gray!65,line width=.35pt] (7.101,-0.439)--(7.229,-0.414);\draw[gray!65,line width=.35pt] (7.229,-0.414)--(7.348,-0.386);\draw[gray!65,line width=.35pt] (7.348,-0.386)--(7.459,-0.355);\draw[gray!65,line width=.35pt] (7.459,-0.355)--(7.560,-0.322);\draw[gray!65,line width=.35pt] (7.560,-0.322)--(7.651,-0.286);\draw[gray!65,line width=.35pt] (7.651,-0.286)--(7.731,-0.248);\draw[gray!65,line width=.35pt] (7.731,-0.248)--(7.799,-0.208);\draw[gray!65,line width=.35pt] (7.799,-0.208)--(7.855,-0.167);\draw[gray!65,line width=.35pt] (7.855,-0.167)--(7.898,-0.124);\draw[gray!65,line width=.35pt] (7.898,-0.124)--(7.928,-0.080);\draw[gray!65,line width=.35pt] (7.928,-0.080)--(7.946,-0.036);\draw[gray!65,line width=.35pt] (7.946,-0.036)--(7.950,0.009);\draw[gray!28,line width=.35pt] (7.950,0.009)--(7.940,0.053);\draw[gray!28,line width=.35pt] (7.940,0.053)--(7.918,0.098);\draw[gray!28,line width=.35pt] (7.918,0.098)--(7.882,0.141);\draw[gray!28,line width=.35pt] (7.882,0.141)--(7.834,0.183);\draw[gray!28,line width=.35pt] (7.834,0.183)--(7.773,0.224);\draw[gray!28,line width=.35pt] (7.773,0.224)--(7.700,0.264);\draw[gray!28,line width=.35pt] (7.700,0.264)--(7.616,0.301);\draw[gray!28,line width=.35pt] (7.616,0.301)--(7.521,0.336);\draw[gray!28,line width=.35pt] (7.521,0.336)--(7.416,0.368);\draw[gray!28,line width=.35pt] (7.416,0.368)--(7.301,0.398);\draw[gray!28,line width=.35pt] (7.301,0.398)--(7.179,0.424);\draw[gray!28,line width=.35pt] (7.179,0.424)--(7.048,0.447);\draw[gray!28,line width=.35pt] (7.048,0.447)--(6.912,0.467);\draw[gray!28,line width=.35pt] (6.912,0.467)--(6.770,0.484);\draw[gray!28,line width=.35pt] (6.770,0.484)--(6.623,0.496);\draw[gray!28,line width=.35pt] (6.623,0.496)--(6.474,0.505);\draw[gray!28,line width=.35pt] (6.474,0.505)--(6.322,0.510);\draw[gray!28,line width=.35pt] (6.322,0.510)--(6.169,0.512);\draw[gray!28,line width=.35pt] (6.169,0.512)--(6.017,0.509);\draw[gray!28,line width=.35pt] (6.017,0.509)--(5.866,0.502);\draw[gray!28,line width=.35pt] (5.866,0.502)--(5.718,0.492);\draw[gray!28,line width=.35pt] (5.718,0.492)--(5.573,0.478);\draw[gray!28,line width=.35pt] (5.573,0.478)--(5.433,0.460);\draw[gray!28,line width=.35pt] (5.433,0.460)--(5.299,0.439);\draw[gray!28,line width=.35pt] (5.299,0.439)--(5.171,0.414);\draw[gray!28,line width=.35pt] (5.171,0.414)--(5.052,0.386);\draw[gray!28,line width=.35pt] (5.052,0.386)--(4.941,0.355);\draw[gray!28,line width=.35pt] (4.941,0.355)--(4.840,0.322);\draw[gray!28,line width=.35pt] (4.840,0.322)--(4.749,0.286);\draw[gray!28,line width=.35pt] (4.749,0.286)--(4.669,0.248);\draw[gray!28,line width=.35pt] (4.669,0.248)--(4.601,0.208);\draw[gray!28,line width=.35pt] (4.601,0.208)--(4.545,0.167);\draw[gray!28,line width=.35pt] (4.545,0.167)--(4.502,0.124);\draw[gray!28,line width=.35pt] (4.502,0.124)--(4.472,0.080);\draw[gray!28,line width=.35pt] (4.472,0.080)--(4.454,0.036);\draw[gray!28,line width=.35pt] (4.454,0.036)--(4.450,-0.009);\draw[gray!65,line width=.35pt] (4.450,-0.009)--(4.460,-0.053);\draw[gray!65,line width=.35pt] (4.460,-0.053)--(4.482,-0.098);\draw[gray!65,line width=.35pt] (4.482,-0.098)--(4.518,-0.141);\draw[gray!65,line width=.35pt] (4.518,-0.141)--(4.566,-0.183);\draw[gray!65,line width=.35pt] (4.566,-0.183)--(4.627,-0.224);\draw[gray!65,line width=.35pt] (4.627,-0.224)--(4.700,-0.264);\draw[gray!65,line width=.35pt] (4.700,-0.264)--(4.784,-0.301);\draw[gray!65,line width=.35pt] (4.784,-0.301)--(4.879,-0.336);\draw[gray!65,line width=.35pt] (4.879,-0.336)--(4.984,-0.368);\draw[gray!65,line width=.35pt] (4.984,-0.368)--(5.099,-0.398);\draw[gray!65,line width=.35pt] (5.099,-0.398)--(5.221,-0.424);\draw[gray!65,line width=.35pt] (5.221,-0.424)--(5.352,-0.447);\draw[gray!65,line width=.35pt] (5.352,-0.447)--(5.488,-0.467);\draw[red!40,line width=.5pt] (4.866,-1.116)--(6.712,0.576);\draw[red!40,line width=.5pt] (7.534,-0.817)--(6.712,0.576);\draw[red!40,line width=.5pt,dashed] (7.534,-0.817)--(4.866,-1.116);\draw[red!40,line width=.5pt] (5.688,1.356)--(6.712,0.576);\draw[red!40,line width=.5pt,dashed] (5.688,1.356)--(4.866,-1.116);\draw[red!40,line width=.5pt,dashed] (5.688,1.356)--(7.534,-0.817);\draw[<->,>=stealth,blue!80!black,line width=1.3pt] (6.912,0.467)--(5.488,-0.467);\shade[ball color=blue] (5.789,-0.270) circle(.07);\shade[ball color=blue] (6.611,0.270) circle(.07);\draw[<->,>=stealth,blue!80!black,line width=1.3pt] (4.601,0.208)--(7.799,-0.208);\shade[ball color=blue] (7.123,-0.120) circle(.07);\shade[ball color=blue] (5.277,0.120) circle(.07);\draw[<->,>=stealth,blue!80!black,line width=1.3pt] (6.200,-1.674)--(6.200,1.674);\shade[ball color=blue] (6.200,0.966) circle(.07);\shade[ball color=blue] (6.200,-0.966) circle(.07);\node[align=center,font=\footnotesize] at (0,-2.3) {questions to the first body:\\the four corners};\node[align=center,font=\footnotesize] at (6.2,-2.3) {questions to the second body:\\the three axes of the edges};\end{tikzpicture}}
\caption{\emph{The questions of the elegant inequality. The three axes on the right pass through the middle points of the opposite edges of the same tetrahedron.}}\label{fig:bell}
\end{figure}

\subsection{What the crystal cannot reach} The most famous inequality is the one of Clauser, Horne, Shimony and Holt \cite{CHSH}. With two axes $a,a'$ and two axes $b,b'$ the quantity $|a\cdot(b+b')+a'\cdot(b-b')|$ is at most $2$ for answers fixed in advance, and at most $2\sqrt2$ for the pair in the state $1$, because $|b+b'|+|b-b'|\leq2\sqrt2$.

\begin{prop}[a maximum that is only approached]\label{prop:chsh}
Let the pair be in the state $1$, or in another state $M$ on a point of the crystal. With axes that have rational components, i.e., the ones of the states on the points of the crystal in \cite{C39}, the value $2\sqrt2$ is approached as much as one wants, but it is never reached. For the state $1$, with the axes of the corners and of the edges of the tetrahedron, the maximum is $\frac43+\frac2{\sqrt3}\approx2.49$.
\end{prop}
\begin{proof}
For the state $M$ the axis $b$ is replaced by $Mb\tilde M/|M|^2$, that is rational too. Then the quantity is rational, and $2\sqrt2$ is not. The rational axes are dense on the sphere, hence it is approached. The second maximum is a finite computation. It is found with $b=x$, $b'=\frac1{\sqrt3}(1,1,1)$, $a=x$ and $a'=\frac1{\sqrt3}(1,-1,-1)$.
\end{proof}
The state is important. If one body of the pair is turned by $45$ degrees around $z$, the axes $x$ and $y$ for both the bodies give exactly $2\sqrt2$, i.e., in this state rational axes are sufficient. But this turn is not a point of the crystal, because the tangent of the half angle is $\sqrt2-1$. As in \cite{C39}, the first statement is not a prediction, because no measurement distinguishes a number from the ones that are arbitrarily near to it.

\section{The group of Lorentz: an algebra, not a time}
There is another surprise in $\HH+i\,\HH$. The elements with $N=1$ are a group, i.e., the complex matrices $2\times2$ with determinant one, and it is well known that they are the double cover of the connected group of Lorentz. Moreover the elements $X$ with $X^\dagger=X$ are $X=x_0+i\,x$, where $x_0$ is real and $x$ is a vector of $\RR^3$, and
\begin{equation}\label{mink} N(X)=x_0^2-|x|^2 , \end{equation}
that is the form of Minkowski. The transformations $X\mapsto A\,X\,A^\dagger$ with $N(A)=1$ preserve it. The \emph{same} imaginary unit that allows two bodies to be independent changes the round space of the quaternions into space and time. It is very tempting to say that we have found the origin of time. Is it true?

First we see what these objects are for a pair. By \eqref{X} the element $X=MM^\dagger$ describes what remains of the first body, and
\[ N(MM^\dagger)=|N(M)|^2 . \]
Hence independent bodies are on the cone of light, and a body in a relation is inside the cone, as if the relation were its mass. The transformations $M\mapsto AM$ with $N(A)=1$ are also physical operations. They are \emph{filters}, i.e., measurements on one body where we keep only one result. They preserve $N(M)$ before the normalisation, and the elements $X$ transform as four-vectors. This was found by Verstraete, Dehaene and De Moor \cite{VDD}, in a more general form.

But in these formulas $x_0$ is not a time. \emph{It is a probability}, i.e., the weight of the state, and $x$ is the direction of a spin and not a place. The sign of $x_0$ is always positive because the probabilities are positive, and not because time has an arrow. In our series the time is found in another way. There are four equal directions, a mirror selects one of them, and the group becomes the one of Lorentz when this direction becomes a real time \cite{C20}. The places of the crystal are in $\HH$, where the form is round, and nothing in this work asks to replace them with the elements $x_0+i\,x$. Such a replacement can be made, and it is the usual passage from the imaginary time to the real one, but it can be made with any imaginary unit. Therefore we do not see here a derivation of the time or of its sign, that remains open in \cite{C38}. It would be a derivation if a principle identified the weight of a state with a direction of the crystal. We do not have it, and \emph{until then we consider the two groups of Lorentz as two uses of the same algebra}.

\section{The accounts}
The accounts are in Table \ref{tab:acc}. If we compare with \cite{C39}, two open points have changed. The use of the complex numbers and the tensor product follow now, together with (B) and (S), from one request, i.e., that independent bodies exist and share one phase that the motions do not see. It is again an exchange of assumptions, and the new one is not small. We think that it is a good one, because without independent bodies we could not even speak of one body, and no experiment could be repeated in another room.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lp{.8\textwidth}@{}}
\toprule
proved & with real numbers the smallest pair has only relations (Prop.~\ref{prop:rel}); \textbf{one common phase and one independent state give the complex tensor product for $N$ bodies} (Thm.~\ref{thm:main}); among the numbers of dimension one and two only $\CC$ allows independent bodies (Prop.~\ref{prop:K}); different phases give at most $2^{N-1}$ copies of this space; the axes of the crystal, for a pair on the crystal, do not reach $2\sqrt2$ (Prop.~\ref{prop:chsh})\\\addlinespace
known & the geometry of a pair and the concurrence \cite{HW,Woo,MD,Lev}; the twelve rotations of the tetrahedron \cite{BDSW}; teleportation \cite{Tel}; the elegant inequality and its test \cite{Gis,And,Sma}; the filters and the group of Lorentz \cite{VDD}; the common phase \cite{Stu,MMG,ABW,Hit,BCB}; other reasons for the complex numbers \cite{Ara,HaW,BW,Nie,Ren} and for the tensor product \cite{CMA}\\\addlinespace
assumed & the description of one body of \cite{C39}; the motions of different bodies commute, and this contains the product of their algebras (B); superposition also for many bodies (S); one phase for all (P)\\\addlinespace
compatible & the rule of the probabilities, used in Sec.~5 and 6\\\addlinespace
false & that divisors of zero are sufficient for independence; that it is sufficient that the turn of one body undoes the turn of another; that the four states of Bell are the four elements of the field; that the group of Lorentz of the pair gives the time\\\addlinespace
open & why there is a phase that the motions do not see, and why it is one; the probabilities and the measurement; the places of the crystal as states; the sign of the time\\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{\emph{The accounts of this work.}}\label{tab:acc}
\end{table}

\section{Conclusions and future developments}
Two bodies can be in a relation, or they can be alone. The relation is a motion, and for it the real numbers are sufficient. In order to be alone each body needs an axis, and the turn around this axis must be invisible to all the others. We have proved that this turn, if it is the same for everybody, is the imaginary unit of quantum mechanics. In this sense \emph{the complex numbers are the price of independence}, and the entanglement is what remains when we pay it, because the sums of independent states are not independent.

The tetrahedron did not enter in the theorem. We find it remarkable that it is waiting at the end of the road, i.e., in the twelve turns that purify a pair, in the half turns that a teleportation must undo, and in the corners and the edges of an experiment on the reality of the answers. These facts were found by other authors with other aims, and the reason is always the same. \emph{The tetrahedron is the smallest solid that cannot be distinguished from a sphere, if we look at it with vectors and with their squares.}

We leave some problems for future works. The first one is the common phase. In our series the light is a phase too, and it would be definitely interesting to know if a phase that is different in each place, and that must be compared along the links, can be read as the independence of bodies in different places. The second one is the rule of the probabilities, that is now the main thing that we take from quantum mechanics without a reason. The third one is the identification of the weight with the time, that we have not found, and that perhaps does not exist.

\subsection*{Reproducibility} The dimensions of the spaces with one phase and with different phases and their parts, the states with a weaker request and the second $J'$ for three bodies, the search of independent states with the numbers of Table \ref{tab:K}, the formulas of Sec.~4, the twelve states, the teleportation, the average on the twelve rotations, the values of the two inequalities, also with a pair turned by $45$ degrees, and the action of the filters were computed with the script \texttt{two\_v2.py}.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}